\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[unicode,hidelinks,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={A Strict Entanglement Area Law for Locally Gapped Frustration-Free Spin Systems in Every Fixed Dimension},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}{Proposition}
\title{A Strict Entanglement Area Law for Locally Gapped \texorpdfstring{F\kern0.04em r}{Fr}ustration-\texorpdfstring{F\kern0.04em r}{Fr}ee Spin Systems in Every Fixed Dimension}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-01}

\begin{document}
\maketitle

\begin{abstract}
We prove a strict area law for the unique frustration-free state of a
finite-range spin system in every fixed dimension $D\ge1$. We assume
bounded site dimension, uniformly bounded interaction strength and a
uniform spectral gap above the ground space of every rectangular
restriction. On a finite box or on $\mathbb Z^D$, the von Neumann
entropy of any finite region is at most a constant times the number
of nearest-neighbor edges crossing its boundary. The region may be
disconnected. In finite volume with ground-state degeneracy, each cut
admits a ground vector satisfying the same bound. We expand products
of ground-space projections on overlapping cubes, count the resulting
terms backwards from the boundary and average over displacements of
the cut to bound the operator Schmidt rank. To isolate the role of the
interaction strength, we construct range-one systems of local dimension
ten in every $D\ge2$ with an exact unit gap on every nonempty box and
half-cube entropy of order $n^D$ on cubes of side $2n$. Their
interaction strengths diverge.
\end{abstract}

\section{The area law and its hypotheses}\label{sec:statement}

A gap above the ground space of a box controls the cost of local
excitations even when that ground space is very large. We use this
fact to bound the entropy across a cut of arbitrary shape. The
proof rests on two geometric estimates in the original lattice
dimension. One counts the terms of a projector expansion and the
other bounds the rank of each term.

A box is a finite product of integer intervals of positive lengths,
including length one. We use the maximum norm for distances and
diameters, and the nearest-neighbor graph for the boundary. Let
$\Lambda$ be a box in $\mathbb Z^D$ with open boundary or the whole
lattice $\mathbb Z^D$. For a finite set $A\subseteq\Lambda$, put
$A^c=\Lambda\setminus A$ and
\begin{equation}\label{eq:edges}
  \partial_\Lambda A=\{\{x,y\}:x\in A,\ y\in A^c,\ \|x-y\|_1=1\}.
\end{equation}
All logarithms are natural unless a base is indicated. A state on
the infinite lattice is a compatible family of local density matrices.

\begin{theorem}[Strict area law]\label{thm:area}
Fix integers $D\ge1$, $q\ge2$, $r\ge1$ and a number $\gamma>0$.
Suppose the following four conditions hold.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item Each site has Hilbert space dimension at most $q$. The
interaction is supported on nonempty sets $X\subseteq\Lambda$ of
diameter at most $r$. For a real range bound one may take its ceiling.

\item Sum all terms with the same assigned support $X$ and subtract
the minimum energy of this sum. The resulting single term $h_X$
satisfies $0\le h_X\le I$ and $\min\operatorname{spec} h_X=0$.
Missing terms are zero.

\item The interaction is frustration-free and its frustration-free
state $\omega$ is unique. Thus $\omega$ is the unique state for
which $\omega(h_X)=0$ for every $X$.

\item Every finite box $Y\subseteq\Lambda$ satisfies
\begin{equation}\label{eq:box-gap}
  H_Y^{\mathrm{orig}}=\sum_{X\subseteq Y} h_X
  \ \ge\ \gamma(I-P_Y),\qquad P_Y=\operatorname{proj}\ker H_Y^{\mathrm{orig}}.
\end{equation}
This includes the full system in finite volume. A zero sum satisfies
\eqref{eq:box-gap}.
\end{enumerate}
Then there is a constant $C(D,q,r,\gamma)$ such that the marginal
$\rho_A$ of $\omega$ on every finite $A\subseteq\Lambda$ satisfies
\begin{equation}\label{eq:area}
  \boxed{\ S(\rho_A)=-\operatorname{Tr}(\rho_A\log\rho_A)
    \ \le\ C(D,q,r,\gamma)\,|\partial_\Lambda A|.\ }
\end{equation}
If uniqueness in \textup{(iii)} is dropped in finite volume, then for
each cut there exists a unit ground vector whose marginal obeys~\eqref{eq:area}
with the same constant. This vector may depend on the cut.
\end{theorem}

The bound contains no factor depending on the diameter, aspect ratio
or number of connected components of $A$, and no logarithm of the
boundary size. One explicit, albeit large, constant is given
in~\eqref{eq:constant}. In particular the estimate is uniform in the thickness
of a finite box. No bound is imposed on the dimensions of the local
ground spaces.

In infinite volume, uniqueness among ground states in the sense of
local stability also suffices, given frustration freeness. Indeed, for
each local operator $O$, positivity and zero expectation imply
$\omega(O^*O h_X)=0$ by Cauchy--Schwarz. Hence
\[
  \sum_X\omega(O^*[h_X,O])
  =\sum_{X:\,X\cap\operatorname{supp} O\ne\varnothing}
       \omega(O^*h_XO)\ge0.
\]
Only finitely many commutators contribute. There is no need to
assume norm convergence of an infinite Hamiltonian sum. The last
assertion of Theorem~\ref{thm:area} will allow us to take the
infinite-volume limit without assuming uniqueness on an exhausting
sequence of boxes.

\subsection{Relation to earlier work}\label{sec:prior}

Hastings~\cite{hastings} proved an area law for one-dimensional
systems with a unique ground state and a global gap. Arad, Kitaev,
Landau and Vazirani~\cite{aklv} improved the quantitative dependence using
approximate ground-space projectors (AGSPs). Both results allow
frustration. For the elementary estimate in Section~\ref{sec:elementary}
we use the detectability lemma of Aharonov, Arad, Landau and
Vazirani~\cite{aalv} in the form developed by Anshu, Arad and
Vidick~\cite{aav}. We include the argument to keep track of the
constants. A related use of locality appears in Anshu, Arad and
Jain~\cite{aaj}, who use a light-cone argument for the detectability
operator in estimating local observables from tensor-network patches.
Gosset and Huang~\cite[Eqs.~(9)--(12)]{gh} bound correlations using
a Chebyshev polynomial in $D_Y^*D_Y$, in our notation. For sufficiently
low degree the causal cone of one observable misses the other.
Inserting the polynomial between them then leaves the ground-state
two-point function unchanged. We use this exact cancellation in the
marked part of a cube sweep.

An earlier area law in several dimensions applies to natural
frustration-free spin-$1/2$ Hamiltonians. For these systems,
de Beaudrap, Osborne and Eisert~\cite[Proposition~1 and Eq.~(47)]{dboe}
bound the entanglement of formation across any cut. For a pure
state this is the entropy of either side. Their natural Hamiltonians
have no isolated subsystems and consist of nearest-neighbor pair
terms, each with an entangled excited state. Our terms may act on
several sites of higher dimension, and we require a uniform gap on
boxes.

For a vertical cut of length $n$ in a two-dimensional
frustration-free system with a unique ground state,
Anshu, Arad and Gosset~\cite[Theorem~4.4]{aag}
obtain, at fixed parameters, the bound
\[
  n^{1+O((\log n)^{-1/5})}.
\]
The multiplicative overhead allowed by this estimate is
subpolynomial. The estimate does not bound that overhead by any
fixed power of $\log n$.
Their equation~(41) minimizes the gap over arbitrary subsets of
terms. They observe immediately afterwards that rectangles suffice.
Arad, Firanko and Jain~\cite[Corollary~2.7]{afj} obtain a near-linear
mutual information bound for the maximally mixed ground state across
a vertical partition, allowing degeneracy. Jauslin and
Lemm~\cite[Theorem~2.8]{jl} state a near-linear bound for a pure
ground vector chosen for a left--right split in two dimensions
under their local-gap hypothesis.
Abrahamsen's AGSP bound~\cite[Proposition~4.3]{abr} applies to
every unit vector in the target space and includes a term
logarithmic in its dimension. For the infinite-volume limit we
need only one ground vector for each cut, but the bound must be
independent of the ground-space dimension.

In two dimensions, OpenAI~\cite[Theorem~1.1]{oai}
gives a linear bound for arbitrary cuts of finite induced
square-lattice domains with a unique ground
state and a global spectral gap. It allows frustrated interactions.
Goel~\cite[Theorem~1.3]{goel} treats all pure states in a ground
space or a sufficiently narrow, isolated lowest band on squares and
tori, with a fixed bound on the dimension of that space or band.
We make no priority claim in two dimensions.
Relative to~\cite{aag}, our argument removes
the entire excess over linear growth and treats arbitrary cuts in
every fixed dimension. Frustration freeness and uniform rectangular
gaps remain essential hypotheses of our argument.

Several extensions use additional geometry or structure of the state.
AxiomMath's cylinder argument~\cite{axiom} groups the columns of a
height-$h$ cylinder over a planar domain into sites of dimension
$q^h$. The planar constant can then depend on $h$.
Gu~\cite{gu} bounds the entropy by the
number of physical cut edges on graphs admitting a planar placement
with bounded fibres and bounded edge stretch, under a global gap
and uniqueness.
Qian~\cite{qian} proves an all-cut estimate for nonnegative amplitudes
whose Born distribution is multivariate totally positive of order two
($\mathrm{MTP}_2$) and has exponentially decaying two-site
covariances. This includes a class of gapped ferromagnetic
transverse-field Ising models. Our proof uses neither an order on a
product basis nor a reduction to a planar lattice.

Our earlier three-dimensional proof already treated disconnected
cuts. It used a split inverse to renew local tests, counted the
nonempty suffix of each history backwards and chose one displaced
cut for the whole history. On general finite domains it measured
the boundary by the sites in crossing interactions. Here the
ambient lattice is an open box or all of $\mathbb Z^D$, so we can
count nearest-neighbor cut edges even when $A$ has holes.
We give explicit scales for every fixed $D\ge1$ and select a ground
vector for each finite cut without restricting the dimension of the
ground space. This lets us exhaust the lattice by boxes whose
ground spaces may be degenerate. The stacked-chain example in
three dimensions extends to every fixed $D\ge2$.

The distinction between entropies matters here.
Kuwahara~\cite{kuwahara} constructs uniformly gapped systems in
dimensions $D\ge2$ with volume-law R\'enyi entropies for
$0<\alpha<1$ and an area law for the von Neumann entropy.
For three-dimensional arrays of gapped frustration-free quantum
wires, the authors of~\cite{tnlean} bound the R\'enyi entropy of
order $1/2$ on cubes after a sparse, bounded-range circuit of weak
local filters close to the identity.
Their Motzkin construction gives a volume lower bound on the
logarithm of the \emph{exact Schmidt rank}.
That quantity alone does not give a lower bound of the same order
on the von Neumann entropy.

In Section~\ref{sec:obstruction} we compute the entropy from the
Schmidt weights. We use the weighted colored Motzkin chain of Zhang,
Ahmadain and Klich~\cite{zak}, which builds on the colored paths of
Movassagh and Shor~\cite{ms}. For the uniform colored chain
of~\cite{ms} the half-chain entropy grows as the square root of
the length. The weights in~\cite{zak} yield a volume law, and
Levine and Movassagh~\cite{lm} give an exponentially small upper
bound on the gap in this regime. We use this known frustration-free
volume law to separate an absolute gap from a gap measured relative
to the interaction strength. Section~\ref{sec:checks} describes the
finite checks accompanying both proofs.

\subsection{Range projections and the interaction boundary}\label{sec:projection}

Write $\widehat h_X$ for the grouped self-adjoint interaction and
put $h_X=\widehat h_X-\lambda_{\min}(\widehat h_X)I$ before taking
its range projection $p_X$. On every box the energy shift preserves
the minimizing space and the gap above it. Allow $0\le h_X\le JI$,
with $J=1$ in the positive convention of Theorem~\ref{thm:area}.
If instead $\|\widehat h_X\|\le1$ before the shift, take $J=2$.
Omit zero terms and keep the assigned supports of the others. By
positivity, the sums of terms and of their range projections have
the same kernel on every box. Since $h_X\le Jp_X$, we have
\begin{equation}\label{eq:projection-gap}
  j=\max(1,\lceil J/\gamma\rceil),\qquad
  H_Y=\sum_{X\subseteq Y}p_X\ \ge\ j^{-1}(I-P_Y).
\end{equation}
Hereafter $H_Y$ denotes the projector sum. Its kernel is nonzero
because the restriction of a frustration-free state is supported
there. In finite volume, a box extending beyond the system is
intersected with $\Lambda$ when we form its Hamiltonian. The
intersection is still a box if nonempty. On the empty intersection
set $P_Y=I$. Extend operators by identities on unused factors.
For geometric intersections we always keep the full ambient boxes.

Let $Z$ be the union of the assigned supports of nonzero projections
meeting both $A$ and $A^c$, and put $B=|Z|$. For each such support,
join a pair of points on opposite sides by a coordinate path in its
smallest enclosing rectangle. This rectangle lies in $\Lambda$ and
has diameter at most $r$. The path contains a crossing edge, so the
whole support lies within distance $r$ of the endpoint in $A$. Thus
\begin{equation}\label{eq:boundary}
  B\le (2r+1)^D|\partial_\Lambda A|.
\end{equation}
If $B=0$ in finite volume, the common kernel factors across the cut
and contains a product ground vector. This case will also be used
in Section~\ref{sec:infinite}. Until then suppose $\Lambda$ is
finite and $B\ge1$, and write $P$ for the projection onto the full
ground space.

\subsection{Outline of the proof}

A sweep $U$ applies successively the ground-space projections of
overlapping cubes of side $3b$. The product need not itself be a
projection. Writing a gate as $I-(I-P_Y)$ introduces a test for a
violation. A long word of tests contains many well-separated tests
that can be moved next to a fresh sweep in the written product. Each
gives a norm gain exponential in $b$. To retain this gain when the
next sweep is expanded, we write each selected test and the gates
affecting it as a sum of small operators, each followed by a new
elementary test nearby.

Every old test consequently has a nearby successor. The last tests
must lie near the cut. Counting these histories backwards controls
both their locations and the times at which they can occur,
uniformly in the volume and the number of sweeps.

For each history we estimate the final sweep and the side projection
at the original cut. A local factor in the remaining product can
straddle the boundary of a growing neighborhood of $Z$ for only
$O(b)$ integer radii. At each such radius it costs $O(b^D)$ in the
logarithm of the operator Schmidt rank. Averaging the sum of these
costs over $b^{D+1}$ radii gives a single displacement for the
entire remaining product. Restoring the cut once costs
$O(Bb^{D(D+1)})$ in log rank. These are the scales
in~\eqref{eq:width}, which recover $b^4$ and $Bb^{12}$ in three
dimensions. We can then fix $b$ independently of the cut.

\section{The elementary sweep and its polynomial approximation}
\label{sec:elementary}

\subsection{Contraction on the excited space}

For the elementary overlaps put
\begin{equation}\label{eq:overlaps}
  v=(2r+1)^D,\qquad d=2^v,\qquad g=vd,\qquad \ell=g+1.
\end{equation}
All supports incident to a given site are subsets of a ball of $v$
sites. At most $d$ supports are therefore incident to that site.
Each support contains at most $v$ sites and meets at most $g$ other
supports. Greedy coloring of the intersection graph gives at most
$\ell$ layers, with disjoint supports within each layer. Restrict
this coloring to each box. In a written product the rightmost
operator acts first.

Let $D_Y$ apply $I-p_X$ once for each support in $Y$, in a fixed
layer order. Starting with $u_0=u\perp\ker H_Y$, denote the
successive vectors in order of action by $u_1,\ldots,u_N$, the
projection tested at step $i$ by $p_i$, and the norm of the
discarded component by $e_i=\|u_i-u_{i-1}\|=\|p_i u_{i-1}\|$.
The orthogonal complement of the kernel is invariant. Pythagoras
gives
\[
  \sum_i e_i^2=\|u\|^2-\|u_N\|^2.
\]
Just after step $i$ we have $p_i u_i=0$. By commutation and
contractivity a later step with disjoint support cannot increase
$\|p_i u_k\|$. An overlapping step $k$ increases it by at most
$e_k$. Thus $\|p_i u_N\|$ is bounded by a sum of at most $g$ of
the $e_k$, and each $e_k$ occurs in at most $g$ such sums.
By~\eqref{eq:projection-gap} and Cauchy--Schwarz,
\begin{equation}\label{eq:detectability}
  j^{-1}\|u_N\|^2\le\sum_i\|p_i u_N\|^2
  \le g^2\sum_i e_i^2.
\end{equation}
Consequently $T_Y=D_Y^*D_Y$ is the identity on the kernel and has
spectrum in $[0,1-\delta]$ on its orthogonal complement, where
\begin{equation}\label{eq:delta}
  \delta=(g^2j+1)^{-1},\qquad s_*=\lceil\sqrt{g^2j+1}\rceil.
\end{equation}

\subsection{A polynomial for the box projection}

We use the normalized Chebyshev filter of
Gosset and Huang~\cite[Eqs.~(9)--(12)]{gh} with $T_Y=D_Y^*D_Y$.
Let $\mathcal T_0=1$, $\mathcal T_1=x$ and
$\mathcal T_{k+1}=2x\mathcal T_k-\mathcal T_{k-1}$ be the Chebyshev
polynomials of the first kind. Set
\begin{equation}\label{eq:filter}
  f_k(x)=\frac{\mathcal T_k(2x/(1-\delta)-1)}
                   {\mathcal T_k((1+\delta)/(1-\delta))}.
\end{equation}
The addition formulas give
$\mathcal T_k(\cos t)=\cos(kt)$ and
$\mathcal T_k(\cosh t)=\cosh(kt)$. Thus $f_k(1)=1$ and the numerator
in~\eqref{eq:filter} is bounded in modulus by one on $[0,1-\delta]$. Since
\[
  \operatorname{arcosh}\frac{1+\delta}{1-\delta}
  =2\operatorname{artanh}\sqrt{\delta}\ge 2\sqrt{\delta},
\]
the spectral theorem gives
\begin{equation}\label{eq:approx}
  \|f_k(T_Y)\|\le1,\qquad
  \|f_k(T_Y)-P_Y\|\le 2e^{-2k\sqrt{\delta}}\le 2e^{-2k/s_*}.
\end{equation}
For norm error $\varepsilon\in(0,1)$ a sufficient degree is
$\lceil\log(2/\varepsilon)/(2\sqrt{\delta})\rceil$. Each monomial
of $f_k(T_Y)$ has at most $2\ell k$ elementary layers with
disjoint supports within each layer. We shall use this observation
on individual products. No estimate of the sum of the absolute
values of the coefficients is needed.

\section{A sweep of cubes and a local estimate}\label{sec:cubes}

\subsection{The covering}

For an integer $b\ge2r$ define
\begin{equation}\label{eq:tiling}
  E_z=bz+[0,b-1]^D,\quad G_z=bz+[-b,2b-1]^D,\quad
  L=3^D,\quad z\in\mathbb Z^D.
\end{equation}
Intervals here denote sets of lattice points. The cells $E_z$ tile
the lattice, and $G_z$ is the union of the $3^D$ cells with indices
within distance one of $z$. Two cubes $G_z,G_{z'}$ intersect
precisely when their indices differ by at most two in each coordinate
(equivalently, $\|b z - b z'\|_\infty \le 2b$). Each cube therefore
meets $5^D-1$ others. Exactly $3^D$ cubes pass through any ambient
site, one for each residue vector modulo three.

Color the cubes by these residue vectors. The $L$ colors are
optimal on the full lattice since the cubes through any site
intersect pairwise. Keeping every cube meeting a nonempty finite
box retains all $L$ labels at any one of its sites. Upon restriction
some gates may coincide or become identities.

Let $U$ be the ordered product of $P_{G_z}$ over cubes meeting
$\Lambda$, first by color and then in a fixed order within each
color. If $x\in E_z$, the whole ball of radius $b$ about $x$ lies
in $G_z$. Every elementary support is therefore covered. The
intersection of the ranges of the cube gates is exactly the common
kernel of the elementary constraints, and all gates fix $P$ on
both sides. A unit vector in $\operatorname{ran}(I-P)$ retaining
norm one after the sweep would have retained its norm at every step,
and hence would be fixed by every gate. Compactness of the unit
sphere in this subspace gives a strict contraction whenever the
subspace is nonzero. Thus, also when $P=I$,
\begin{equation}\label{eq:convergence}
  UP=PU=P,\qquad U^n\longrightarrow P\quad\text{in operator norm}.
\end{equation}
No uniform rate in~\eqref{eq:convergence} will be required.

\subsection{The marked subproduct}

A \emph{test} $V$ is either a cube test $Q_z=I-P_{G_z}$ with
footprint $G_z$ and representative $bz$, or an elementary test $p_X$
with footprint $X$ and a fixed representative $x_X\in X$. Retain
the footprints even when the action is trivial. Starting at the
test, scan the written $U$ from left to right. Mark a gate if its
footprint meets the test or any previously marked footprint.
Let $U_V$ be the product of marked gates in their original order.
Every unmarked gate misses the test and all earlier marked gates.
Moving the unmarked gates to the left therefore preserves the
relative order of every overlapping pair.

Write $x_V$ for the representative of $V$. Every marked gate can be
reached from the test by a chain of successively intersecting gates
in increasing order of position. Consecutive gates in the chain
have distinct colors, and the color order can only advance. Thus
the chain contains at most $L$ gates. Its first intersection lies
within $2b$ of $x_V$ and each cube extends the chain by at most $3b$.
For integer $c\ge0$, a ball of radius $cb$ meets at most $(2c+3)^D$
cells, by counting intervals along each axis. Define
\begin{equation}\label{eq:neighborhood}
  \begin{aligned}
    R&=3(L+2), & R_V&=\{x:\|x-x_V\|_\infty\le Rb\},\\
    N(c)&=(2c+3)^D, & N_0&=N(R).
  \end{aligned}
\end{equation}
The test and every marked footprint lie in $R_V$. The distinct
representatives $bz$ occupy distinct cells, so there are at most
$N_0$ marked gates.

\begin{lemma}[Local violation]\label{lem:local}
Choose the degree $k$ and the constant $h$ subject to
\begin{equation}\label{eq:degree}
  k=\left\lfloor\frac{b}{4r\ell N_0}\right\rfloor,\qquad
  h=4r\ell N_0 s_*,\qquad b\ge8r\ell N_0.
\end{equation}
For either kind of test,
\begin{equation}\label{eq:violation}
  \|V U_V\|\le 2N_0\sqrt{jd(3b)^D}\,e^{-b/h}.
\end{equation}
\end{lemma}

\begin{proof}
For an elementary test take $p_X=V$. For a cube test take any
$p_X$ with $X\subseteq G_z$. The cube $G$ associated with the cell
containing $x_X$ is marked since it meets the test at $x_X$.
Write $U_V=F P_G E$ and form $\widetilde F$ by replacing every
$P_Y$ in $F$ by $f_k(T_Y)$. All old and new factors are
contractions. Telescoping, using~\eqref{eq:approx} and
$k\ge b/(8r\ell N_0)$, gives
\[
  \|F-\widetilde F\|\le 2N_0e^{-2k/s_*}\le 2N_0e^{-b/h}.
\]

Here the causal cone must stay inside the cube protected by $P_G$.
Consider any product of monomials in $\widetilde F$. Scan its
elementary gates from left to right starting at $p_X$. The initial
support has radius at most $r$ about $x_X$. An intersecting chain
can use at most one gate per disjoint layer and extend by at most
$r$ in that layer. Thus all its marked supports lie within
\begin{equation}\label{eq:reach}
  r(1+2\ell kN_0)\le r+b/2\le b
\end{equation}
of $x_X$. They are contained in $G$, so their product fixes $P_G$.
All unmarked gates may be moved to the left of $p_X$, leaving
$p_XP_G=0$ after the marked gates act on $P_G$. The constant
monomial gives zero as well. Hence $p_X\widetilde F P_G=0$
exactly, and $\|p_XU_V\|\le 2N_0e^{-b/h}$.

For a cube test apply~\eqref{eq:projection-gap} to $U_Vu$ for a unit vector $u$
and take the supremum. We obtain
\begin{equation}\label{eq:cube-violation}
  \|Q_z U_V\|^2\le j\sum_{X\subseteq G_z}\|p_XU_V\|^2
  \le jd(3b)^D(2N_0e^{-b/h})^2.
\end{equation}
There are at most $d$ choices of support per representative site,
and the estimate includes an empty sum. This proves~\eqref{eq:violation} for
the marked subproduct itself.
\end{proof}

For an integer $n\ge1$ write $\beta(n)=1+\lfloor\log_2 n\rfloor$,
so that $\log n\le\beta(n)$. Impose the additional condition
\begin{equation}\label{eq:absorb}
  2h\,\beta\big(2N_0 j^2d(3b)^D\big)\le b.
\end{equation}
Since $j\sqrt{jd(3b)^D}\le j^2d(3b)^D$, it follows from~\eqref{eq:violation}
that
\[
  j\|VU_V\|\le e^{-b/(2h)}.
\]
This estimate permits one inverse of norm at most $j$ in the next
step. We fix $b$ in Section~\ref{sec:rank}.

\section{Rewriting an ordered product}\label{sec:rewrite}

A \emph{word} $W$ consists of a sublist of the $Q_z$ in the written
sweep order followed by elementary tests in a fixed order, the
representatives of the latter being at pairwise distances greater
than $3b$. The empty word is $I$. We distinguish labels even when
the operators agree. By the range bound the elementary tests are
disjoint, so a word has at most $L+1$ layers. In a word each cell
contains at most one cube representative and at most one elementary
representative.

We use the constants
\begin{equation}\label{eq:constants}
  \begin{aligned}
    C_2&=6(L+1)+2R+4, & C_3&=2N(C_2), & a&=(2hC_3)^{-1},\\
    C_4&=C_2+R, & C_5&=3(2L+1), & c&=2R,\\
    f&=1+N(R+3L), & \mu&=d(2R+1)^D.
  \end{aligned}
\end{equation}
For a cut $A$, the operator Schmidt rank $\operatorname{sr}_A(F)$
is the least number of product operators on $A$ and $A^c$ whose
sum is $F$. Distributing the decompositions shows that this rank
is subadditive under addition and submultiplicative under ordered
multiplication.

\begin{lemma}[One step]\label{lem:step}
Every word of length $s$ has an exact expansion
\begin{equation}\label{eq:rewrite}
  WU=\sum_\nu \epsilon_\nu A_\nu W'_\nu,\qquad
  \epsilon_\nu\in\{-1,1\},\qquad
  \|WU\|,\ \|A_\nu\|\le e^{-a\,b\,s}.
\end{equation}
The outputs $W'_\nu$ are words. The expansion has the following
properties.
\begin{enumerate}
\item Each $A_\nu$ is a product of at most $fs$ factors of footprint
diameter at most $cb$. Each factor whose footprint misses $Z$ has
operator Schmidt rank at most two across $A$.
\item Every input representative is within $C_4b$ of an output
representative. In particular, every successor of a nonempty
word is nonempty.
\item Given both words, there are at most $(\mu b^D)^s$ choices
in the expansion.
\item For $s>0$ we have $P A_\nu=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the empty word expand all gates as $P_{G_z}=I-Q_z$ in their
written order. Each sublist occurs once with its inclusion--exclusion
sign and $A_\nu=I$. Suppose henceforth that $s>0$.

\smallskip
\noindent\emph{Selection of tests.}
Call a letter exposed if its footprint misses all letters to its
right. Starting from any letter, follow later intersecting letters
until reaching an exposed one. The layer index strictly increases,
so the chain contains at most $L+1$ letters. Intersecting
footprints have representatives at distance at most $6b$.
Choose greedily in written order a maximal set $\mathcal J$ of
exposed letters whose representatives are separated by more than
$(2R+4)b$. The chain bound and maximality place every representative
within $C_2 b$ of a selected one. By~\eqref{eq:neighborhood} and the bound of two
representatives per cell,
\begin{equation}\label{eq:density}
  s\le C_3|\mathcal J|.
\end{equation}

Move the selected letters to the right end of $W$, leaving $W_0$.
Denote their tests, marked products and boxes by $V_i,U_i,R_i$,
respectively, for $i\in\mathcal J$. The boxes have pairwise
distances greater than $4b$. No gate is marked for two selected
letters. A gate unmarked in all the scans misses each selected test
and every earlier gate marked in any scan. Thus the forward
reordering works simultaneously. If $U_0$ is the unmarked product,
then
\begin{equation}\label{eq:split}
  WU=W_0 U_0\prod_{i\in\mathcal J} T_i',\qquad T_i'=V_i U_i.
\end{equation}
The products for distinct $i$ commute by disjointness.
Lemma~\ref{lem:local} with~\eqref{eq:absorb}, followed by~\eqref{eq:density}, gives
\[
  \|WU\|\le \prod_{i\in\mathcal J}\|T_i'\|
      \le e^{-b|\mathcal J|/(2h)}\le e^{-a\,b\,s}.
\]

\smallskip
\noindent\emph{One new violation in each selected box.}
Every constraint of a gate $P_G$ in $U_i$ occurs in $H_{R_i}$.
Thus each gate fixes $\ker H_{R_i}$, and for the same reason $V_i$
annihilates this kernel. In particular $T_i'P_{R_i}=0$. For a
positive operator $H$, let $H^+$ be its inverse on the positive
spectral subspace and zero on the kernel. We claim that
\begin{equation}\label{eq:renewal}
  T_i'=\sum_{X\subseteq R_i} F_{i,X}\,p_X,\qquad
  \|F_{i,X}\|\le j\|T_i'\|\le e^{-b/(2h)}.
\end{equation}
We assign $R_i$ as the footprint of $F_{i,X}$. If $R_i$ meets $Z$,
take $F_{i,X}=T_i'H_{R_i}^+$. Indeed
$H_{R_i}^+H_{R_i}=I-P_{R_i}$, and~\eqref{eq:projection-gap} gives
$\|H_{R_i}^+\|\le j$.

When $R_i$ misses $Z$, the inverse of a sum on two tensor factors
need not be a product. To control the rank, write
\[
  H_{R_i}=H_l\otimes I+I\otimes H_r
\]
on the two sides of the cut within $R_i$. Denote the respective
kernel projections by $P_l,P_r$. Both kernels are nonzero, since
$P_{R_i}=P_l\otimes P_r$ is nonzero. Tensoring any positive-energy
eigenvector on one side with a unit ground vector on the other
shows by~\eqref{eq:projection-gap} that each positive eigenvalue on either side is
at least $1/j$. This argument also applies if one side has no
positive eigenvalues. Now use
\begin{equation}\label{eq:inverse}
  I-P_l\otimes P_r
  =(H_l^+\otimes I)(H_l\otimes I)
   +(P_l\otimes H_r^+)(I\otimes H_r).
\end{equation}
For $X$ on the left take $F_{i,X}=T_i'(H_l^+\otimes I)$, and for
$X$ on the right take $F_{i,X}=T_i'(P_l\otimes H_r^+)$. This
proves~\eqref{eq:renewal}. For each cube $G$ in $U_i$, every
constraint in $H_G$ is one-sided. Hence $\ker H_G$ is the tensor
product of the two side kernels on $G$, and its projection $P_G$
factors. The test $V_i$ is one-sided or the identity minus
a product. It has rank at most two, and so does $F_{i,X}$. We have
used only the gap on the box $R_i$, regardless of the shapes of
its two parts.

\smallskip
\noindent\emph{The reverse scan.}
Scan $U_0$ in written order from right to left, marking a gate
if it meets $\bigcup_i R_i$ or any gate previously marked in this
scan. Every unmarked gate misses all marked gates originally to
its right. Moving the unmarked gates to the right therefore gives
$U_0=U_{\mathrm{near}}U_{\mathrm{far}}$ with both internal orders
preserved. Each marked gate has a chain of at most $L$ cubes to
some $R_i$, placing its representative within $(R+3L)b$ of
$x_{V_i}$. Hence there are at most $N(R+3L)|\mathcal J|$ near
gates. Each far gate misses every $R_i$ and commutes with all the
coefficients in~\eqref{eq:renewal}, even if it fails to commute with some
neighbors in $U_0$.

Substitute~\eqref{eq:renewal} in~\eqref{eq:split}, move the far product past the
coefficients and expand only that product. A choice of one $X_i$
in each selected box and an ordered sublist $S$ of the far gates
gives
\begin{equation}\label{eq:transition}
  \begin{aligned}
    A_\nu&=W_0 U_{\mathrm{near}}\prod_{i\in\mathcal J} F_{i,X_i},
       \qquad \epsilon_\nu=(-1)^{|S|},\\
    W'_\nu&=\left(\prod_{z\in S}^{\mathrm{written}} Q_z\right)
             \left(\prod_{i\in\mathcal J}p_{X_i}\right).
  \end{aligned}
\end{equation}
The elementary tests can be put in the prescribed order because
the boxes are separated by more than $4b$. If any box offers no
choice of $X_i$, the sum is zero. In this derivation no pair of
overlapping noncommuting operators has been interchanged.

The number of factors in $A_\nu$ is at most
\[
  s-|\mathcal J|+N(R+3L)|\mathcal J|+|\mathcal J|\le fs.
\]
Their diameters are bounded by $cb$. The rank bound follows
from~\eqref{eq:renewal}--\eqref{eq:inverse} and the same factorization for any cube
missing $Z$. Submultiplicativity of the norm and~\eqref{eq:density},~\eqref{eq:renewal}
give $\|A_\nu\|\le e^{-a\,b\,s}$. Each selected letter has a successor
in its box, so every input letter has a successor within
$(C_2+R)b$. There are at most $d(2Rb+1)^D\le\mu b^D$ choices
per selected box, and the output determines $S$.

Finally, if $W_0$ is nonempty then $PW_0=0$. Otherwise
$PU_{\mathrm{near}}=P$ and $PF_{i,X_i}=0$ since $PV_i=0$.
This proves the last assertion.
\end{proof}

\section{Histories counted from the boundary}\label{sec:histories}

Let $P_{\mathrm{side}}$ project onto the common kernel of all
constraints supported on one side or the other. It is a tensor
product across the cut and satisfies
$PP_{\mathrm{side}}=P_{\mathrm{side}}P=P$. Denote by $N_t(Z)$ the
set of ambient lattice points at distance at most $t$ from $Z$.

\begin{lemma}[Last sweep]\label{lem:last}
The operator $UP_{\mathrm{side}}$ equals a product of at most
$N(3L)B$ cube gates followed, in written order, by $P_{\mathrm{side}}$.
If $WUP_{\mathrm{side}}\ne0$, every representative in $W$ lies
within $C_5 b$ of $Z$.
\end{lemma}

\begin{proof}
Every vector in $\operatorname{ran}P_{\mathrm{side}}$ initially
satisfies each constraint disjoint from $Z$. Suppose the current
vector satisfies all constraints disjoint from $N_t(Z)$. In a
layer, apply first the operations disjoint from $N_t(Z)$, as we
may by disjointness within the layer. A cube projection among
these acts as the identity and a test among them annihilates the
vector. All remaining operations have support in $N_{t+3b}(Z)$.
Constraints disjoint from this larger set commute with the remaining
operations and stay satisfied. The criterion for deleting a cube
gate is geometric and works on the whole initial range.

Iterate in order of action through the $L$ layers of $U$ and then
at most $L+1$ layers of $W$. The retained cube representatives lie
in $N_{3Lb}(Z)$ and all surviving test representatives lie in
$N_{3(2L+1)b}(Z)$. Counting cells by~\eqref{eq:neighborhood} gives the assertion.
\end{proof}

\subsection{Counting the expansion}

For $n\ge1$ expand the leftmost $U$ of $U^{n+1}P_{\mathrm{side}}$
into signed cube words $W_1$. Apply~\eqref{eq:rewrite} to $W_iU$ for
$1\le i<n$, leaving one final sweep intact. A \emph{history}
records the words, choices and signs. Its contribution and length
are, respectively,
\begin{equation}\label{eq:history}
  \pm A_1\cdots A_{n-1}W_n U P_{\mathrm{side}},\qquad
  m=\sum_{i=1}^n |W_i|.
\end{equation}
Here $A_i$ are the successive coefficients. A transition from an
empty word contributes the identity apart from the sign. Applying
\eqref{eq:rewrite} also to the norm of $W_nU$ bounds the norm of~\eqref{eq:history} by
$e^{-a\,b\,m}$. Omit histories for which $W_nUP_{\mathrm{side}}=0$.

\begin{lemma}[Uniform count]\label{lem:count}
With
\begin{equation}\label{eq:count}
  u=u(b)=\max\{N(C_4),N(C_5)\}\,\beta\big(2(1+d b^D)\big)
                 +\beta(2\mu b^D),
\end{equation}
the number of remaining histories of length $m$ is at most
$\exp(u(B+m))$, independently of $n$.
\end{lemma}

\begin{proof}
Representatives in $k'$ balls of radius $Cb$ occupy at most
$k'N(C)$ cells. Each cell offers one cube label or none, and at
most $db^D$ elementary labels or none. The order is fixed, so there
are at most $[2(1+db^D)]^{k'N(C)}$ possible words.

First fix the list of word lengths. Start at $W_n$ with $k'=B$
and $C=C_5$ by Lemma~\ref{lem:last}. Given $W_{i+1}$, use
$k'=|W_{i+1}|$ and $C=C_4$ for $W_i$ by Lemma~\ref{lem:step}.
Summing these values of $k'$ gives at most $B+m$. For specified
words, the product of the transition multiplicities is bounded by
$(\mu b^D)^m$. The initial expansion has multiplicity one.

All empty words form a prefix because a nonempty word has no empty
successor. For $m>0$ the positive lengths form a composition of $m$.
Choosing breaks between successive units gives at most $2^{m-1}$
such lists. For fixed $n$ each list determines the number of
leading empty words. For $m=0$ there is one history. In all
cases the count is bounded by
\[
  [2(1+db^D)]^{\max\{N(C_4),N(C_5)\}(B+m)}(2\mu b^D)^m.
\]
Taking logarithms and using the definition of $\beta$ proves the
claim.
\end{proof}

\subsection{Stabilization and truncation}

For a nonnegative integer $M$ sum~\eqref{eq:history} over histories with $m\le M$,
taking $n\ge M+1$, and call the sum $K_M$. The first word must be
empty, since otherwise $m\ge n$. All choices in~\eqref{eq:rewrite} depend only
on the word and the fixed cut, independently of the step number.
For $n>M+1$, removing the first empty word replaces an empty-input
transition by the identical initial expansion. It preserves the
coefficient, sign, total length and last word. Prepending an empty
word reverses the operation. The truncated sum is thus exactly
independent of $n$ in the indicated range. This is an identity of
signed operator products and requires no auxiliary state on a space
of histories.

Suppose $ab>u$. Bound the omitted terms by Lemma~\ref{lem:count}
before passing to the limit $U^{n+1}P_{\mathrm{side}}\to P$
in~\eqref{eq:convergence}. We obtain
\begin{equation}\label{eq:truncation}
  \|K_M-P\|\le e^{uB}\sum_{m>M} e^{-(ab-u)m},
  \qquad PK_M=K_MP=P.
\end{equation}
For the two identities on the ground space, the all-empty history
contributes $UP_{\mathrm{side}}$. Every other history annihilates
$P$ on the right because $W_n$ is nonempty. On the left use
property~4 of Lemma~\ref{lem:step} at the first nonempty input,
or $PW_n=0$ if the first nonempty word is last. Both identities
hold for a ground space of arbitrary dimension.

\section{The rank of a history and the choice of scale}\label{sec:rank}

\subsection{Displacing the cut}

Expanding in matrix units shows that an operator supported on $v'$
sites has operator Schmidt rank at most $q^{2v'}$. Similarly, moving
one site across the cut increases the rank by a factor of at most
$q^2$, by expanding the tensor factor at that site in each summand.
For any other cut $A'$ this gives
\begin{equation}\label{eq:cut-shift}
  \operatorname{sr}_A(F)\le q^{2|A\triangle A'|}\operatorname{sr}_{A'}(F).
\end{equation}
We keep the common factor $UP_{\mathrm{side}}$ at the original cut.
By Lemma~\ref{lem:last} its log rank there is at most
$2N(3L)B(3b)^D\beta(q)$, since $P_{\mathrm{side}}$ is a product.
For any nonzero contribution~\eqref{eq:history} the remaining operator
$F=A_1\cdots A_{n-1}W_n$ is a product of at most $fm$ factors of
diameter at most $cb$. Every factor whose footprint misses $Z$ has
rank at most two across $A$. For the final tests this follows from
the same factorization used in~\eqref{eq:inverse}.

Choose the width, the truncation and the displaced regions by
\begin{equation}\label{eq:width}
  \begin{aligned}
    w&=b^{D+1},\qquad M=Bw^D=Bb^{D(D+1)},\\
    A_t&=A\setminus N_t(Z),\qquad 0\le t<w,\quad t\in\mathbb Z.
  \end{aligned}
\end{equation}
Consider a factor $G$ of $F$ with footprint $Y$. The largest and
smallest values on $Y$ of the integer distance to $Z$ differ by
at most $cb$. The footprint straddles $N_t(Z)$ only for $t$ from
the minimum through one less than the maximum. For each of these
at most $cb$ values the log rank is at most $2(cb+1)^D\beta(q)$.

If $Y$ is wholly inside $N_t(Z)$, the factor acts on the complement
of $A_t$. If $Y$ is wholly outside, it misses $Z$ and the cut on
$Y$ is unchanged. In the latter case the decomposition on the
local tensor factors of $Y$ suffices, since the identities off $Y$
are products. It follows that
\begin{equation}\label{eq:average}
  \begin{aligned}
    \frac1w\sum_{t=0}^{w-1}\log\operatorname{sr}_{A_t}(G)
      &\le \log 2+\frac{cb}{w}\,2(cb+1)^D\beta(q)\\
      &\le v_*:=1+2c(c+1)^D\beta(q).
  \end{aligned}
\end{equation}
Average the sum of these logarithms over the same $t$ for all
factors. By submultiplicativity there is a \emph{single} $t$ for
the entire ordered product such that
$\log\operatorname{sr}_{A_t}(F)\le f v_*m$. Restore the cut once
by~\eqref{eq:cut-shift}, using
\[
  |A\triangle A_t|\le B(2w+1)^D\le 3^D M.
\]
We may now multiply by $UP_{\mathrm{side}}$ at the original cut.
Since $b^D\le w^D$, we get
\begin{equation}\label{eq:history-rank}
  \log\operatorname{sr}_A(FUP_{\mathrm{side}})
  \le f v_* m+ p M,\qquad
  p=2\cdot 3^D\beta(q)(1+N(3L)).
\end{equation}
Different histories may use different displacements because~\eqref{eq:history-rank}
is already an estimate at $A$. The order of the gates has remained
fixed throughout.

\subsection{Balancing rank and error}

Put $\chi=\max(2,\operatorname{sr}_A(K_M))$. Summing ranks over
the histories by Lemma~\ref{lem:count} and~\eqref{eq:history-rank}, and using
$\log(M+1)\le M$ and $B\le M$, gives
\begin{equation}\label{eq:rank}
  \begin{aligned}
    \operatorname{sr}_A(K_M)&\le(M+1)e^{u(B+M)+(f v_*+p)M},\\
    \log\chi&\le\rho M,\qquad \rho=\rho(b)=1+2u+f v_*+p.
  \end{aligned}
\end{equation}
The second inequality includes the degenerate case $\chi=2$,
even when $\operatorname{sr}_A(K_M)=1$, since
$\log 2\le 1\le M\le\rho M$.

For an integer prescription, try $b=2^t$ for $t=1,2,4,8,\ldots$
and use the first value satisfying
\begin{equation}\label{eq:scale}
  b\ge 8r\ell N_0,\quad
  b\ge 2h\,\beta\big(2N_0 j^2 d(3b)^D\big),\quad
  b\ge16h C_3\rho(b).
\end{equation}
The first lower bound is constant, and the other two grow at most
linearly in $t$ by~\eqref{eq:count} and~\eqref{eq:rank}. This procedure terminates
for every fixed choice of parameters. It determines $b$ without
reference to $B$ or the system size.

Now $ab\ge8\rho\ge8$ and $u\le ab/8$. The geometric series
in~\eqref{eq:truncation} has ratio at most $e^{-7ab/8}<1/2$. Its first term,
including the prefactor, is at most
$\exp(uB-(ab-u)(M+1))\le e^{-3abM/4}$. Together with~\eqref{eq:rank}
this gives
\begin{equation}\label{eq:agsp}
  \Delta:=\|K_M-P\|\le 2e^{-3abM/4},\qquad
  \chi\Delta\le 2e^{-5abM/8}<\tfrac12.
\end{equation}
This is the AGSP estimate. The polynomial degree in~\eqref{eq:degree} serves
only to approximate the local projections in the norm estimate.
The final operator $K_M$ is a sum of ordered products involving
inverses on bounded boxes. Its rank bound follows from~\eqref{eq:history}--\eqref{eq:rank}
without a polynomial representation in the full Hamiltonian.

\section{A ground vector of small entropy for each cut}\label{sec:entropy}

The choice of vector matters. Give each site two qubits and take
as its only interaction the projection onto $|1\rangle$ on the
first qubit. Every nonempty box has gap one. The free qubits admit
a product state. They can also be paired across a cut into equal
halves, with one Bell pair for every site on the left.

We adapt the product-overlap argument of Arad, Landau and
Vazirani~\cite{alv} by optimizing the overlap with the entire
ground space for the given cut.
Write $K=K_M$ and maximize $\|P\phi\|^2$ over unit product vectors
$\phi$ for the given cut. The maximum $\lambda$ exists by
compactness and is positive because product vectors span the space.
At a maximizer put $\Omega=P\phi/\sqrt{\lambda}$. For every unit
product vector $\psi$,
\begin{equation}\label{eq:overlap}
  |\langle\Omega,\phi\rangle|^2=\lambda,\qquad
  |\langle\Omega,\psi\rangle|^2\le\|P\psi\|^2\le\lambda.
\end{equation}
Maximizing the squared product overlap first over the right vector
and then over the left gives the largest eigenvalue of the left
marginal. Hence $\lambda$ is the largest squared Schmidt coefficient
of $\Omega$.

Write these squared coefficients in decreasing order as
$\lambda_1=\lambda\ge\lambda_2\ge\cdots$. For any vector $\zeta$
of Schmidt rank at most $k'$,
\[
  |\langle\Omega,\zeta\rangle|^2
       \le \|\zeta\|^2\sum_{i\le k'}\lambda_i.
\]
Indeed, project onto the left support of $\zeta$ and apply
Cauchy--Schwarz. In an eigenbasis of the left marginal, the
diagonal entries of this projection lie in $[0,1]$ and sum to at
most $k'$. Its weight is therefore at most the sum of the largest
$k'$ eigenvalues.

By~\eqref{eq:truncation}, $PK\phi=P\phi$ and $(K-P)\phi$ is orthogonal to the
whole ground space. The vector $K\phi$ has rank at most $\chi$,
squared norm at most $\lambda+\Delta^2$ and squared overlap
$\lambda$ with $\Omega$. The preceding estimate and~\eqref{eq:agsp} imply
\begin{equation}\label{eq:largest}
  \lambda\le\chi\lambda(\lambda+\Delta^2),
  \qquad \lambda\ge 1/\chi-\Delta^2\ge 1/(2\chi).
\end{equation}
An operator of Schmidt rank at most $\chi$ applied to a vector of
Schmidt rank $k'$ gives a sum of at most $\chi k'$ product vectors.
Moreover,~\eqref{eq:truncation} gives $K^i-P=(K-P)^i$ for $i\ge1$, even though
$K$ need not be Hermitian. Thus $K^i\phi/\sqrt{\lambda}$ has rank
at most $\chi^i$ and is within $\Delta^i/\sqrt{\lambda}$ of
$\Omega$. Projecting onto the complement of its left support and
using~\eqref{eq:largest} gives
\begin{equation}\label{eq:tail}
  \sum_{l>\chi^i}\lambda_l\le 2\chi\Delta^{2i}
                  \le 2\chi(2\chi)^{-2i}.
\end{equation}

Draw an index $l$ with probabilities $\lambda_l$ and let $I_*$
be the first integer $i\ge1$ for which $l\le\chi^i$. Summing~\eqref{eq:tail}
yields
\[
  \mathbb E I_* = 1+\sum_{i\ge1}\Pr(I_*>i)
       \le 1+\frac{2\chi}{4\chi^2-1}\le2.
\]
Comparison with the probability distribution $2^{-i}$ on positive
integers gives $H(I_*)\le(\log 2)\mathbb E I_*$, where $H$ denotes
Shannon entropy. To see this, apply $\log x\le x-1$ to the ratio of
the comparison probability to the actual probability at each point
of positive mass, and sum with the actual weights. Conditional on
$I_*=i$ the entropy is at most $\log(\chi^i)$ by the same comparison
with the uniform distribution. Splitting the Shannon sum into these
groups gives
\begin{equation}\label{eq:entropy}
  S(\rho_A^\Omega)\le(\log 2+\log\chi)\mathbb E I_*
  \le 2\log(2\chi)\le 2(1+\rho w^D)B.
\end{equation}
This proves the finite-volume existence assertion, including the
case $B=0$ treated in Section~\ref{sec:projection}. For a unique
ground state the resulting marginal is that of the same state for
every cut. By~\eqref{eq:boundary} we may take in~\eqref{eq:area}
\begin{equation}\label{eq:constant}
  \boxed{\displaystyle C(D,q,r,\gamma)
    =2(2r+1)^D\left(1+\rho(b)b^{D(D+1)}\right).}
\end{equation}
Use~\eqref{eq:projection-gap}, \eqref{eq:overlaps}, \eqref{eq:delta},
\eqref{eq:tiling}, \eqref{eq:neighborhood}, \eqref{eq:degree},
\eqref{eq:constants}, \eqref{eq:count} and \eqref{eq:average}--\eqref{eq:scale}
in that order, with $J=1$ for the normalized positive
interaction. The choice $J=2$ covers both normalization conventions.
The elementary counting bounds are deliberately loose. Even at
fixed range, for example, $d$ in~\eqref{eq:overlaps} grows rapidly with the
dimension.

\section{The infinite lattice}\label{sec:infinite}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:area}]
Fix a finite $A\subset\mathbb Z^D$ and exhaust the lattice by
increasing boxes containing $A$ and its nearest neighbors. The
restriction of a frustration-free state to each box is supported on
its kernel, since the sum of the expectations of its positive terms
is zero. For this particular $A$ choose in each box the ground
vector of Section~\ref{sec:entropy}, or a product ground vector
when $B=0$. The boundary count in~\eqref{eq:edges} already equals that of the
infinite lattice, and the parameters for the interactions and the
gaps of all subboxes are unchanged.

On each fixed box of the exhaustion, the marginals, once defined,
lie in a compact set of matrices. A diagonal subsequence converges
on every such box. The limits are compatible by continuity of the
partial trace and define a state on the lattice. Each fixed
interaction eventually occurs in all the boxes, so its expectation
vanishes in the limit. By uniqueness the limiting state is $\omega$.
On the fixed finite space of $A$, continuity of eigenvalues and of
$-x\log x$ at zero gives continuity of entropy. Passing~\eqref{eq:area} to
the limit along this subsequence proves the assertion. No uniform
continuity estimate in growing dimension is required.
\end{proof}

The rectangular gap entered in three places, namely~\eqref{eq:detectability}, \eqref{eq:cube-violation}
and~\eqref{eq:renewal}--\eqref{eq:inverse}. We used no gap for the sum defining
$P_{\mathrm{side}}$. We assumed neither commutation of intersecting
constraints nor local topological quantum order, and allowed
arbitrarily large local kernels. The proof requires frustration
freeness and uniform rectangular gaps. It gives no conclusion for
general frustrated Hamiltonians or from a full-system gap alone.

\section{The interaction scale and a volume law}\label{sec:obstruction}

We next show why the strength of the grouped terms enters the
hypotheses. Throughout this section the gap of a positive operator
with nonzero kernel means its smallest strictly positive eigenvalue
when such an eigenvalue exists.

\begin{proposition}[Exact unit gaps on boxes]\label{prop:volume}
For every fixed $D\ge2$ there is a family of frustration-free
Hamiltonians on $\Lambda_n=\{1,\ldots,2n\}^D$ of range one and
local dimension ten, with one positive interaction per assigned
support and with unbounded interaction strengths. The ground state
is unique. Every nonempty rectangular restriction has gap exactly
one, including singleton boxes and the full cube. For the half-cube
$A_n=\{x\in\Lambda_n:x_1\le n\}$ and all sufficiently large $n$,
\begin{equation*}
  S(\rho_{A_n})\ \ge\ (2n)^{D-1}\frac{n\log 2}{4},
  \qquad |\partial_{\Lambda_n} A_n|=(2n)^{D-1}.
  \tag{C1}\label{eq:volume}
\end{equation*}
In particular $S(\rho_{A_n})=\Theta(n^D)$.
\end{proposition}

The construction starts with the two-color weighted Motzkin chain
of~\cite{zak}. We give a direct proof for the chosen weights,
rescale the chain to control all intervals simultaneously and use
a separate two-state spin at each site to set the smallest
excitation energy on every box.

\subsection{The chain and its common kernel}\label{sec:chain}

Use the orthonormal letters $0,u_1,u_2,d_1,d_2$ at each of $2n$
sites. For a vector $v$ write $[v]=|v\rangle\langle v|$, without
dividing by its squared norm. On every neighboring pair place the
sum, over $a=1,2$, of the three move terms
\begin{equation*}
  [\,|u_a0\rangle-2|0u_a\rangle\,],\quad
 [\,|0d_a\rangle-2|d_a0\rangle\,],\quad
 [\,|u_ad_a\rangle-2|00\rangle\,],
  \tag{C2}\label{eq:moves}
\end{equation*}
together with the two forbidden-pair terms
$[\,|u_a d_b\rangle\,]$ for $a\ne b$. At the first site add the
projection onto the two down letters and at the last the projection
onto the two up letters. Denote the sum by $K_n$. Each move term
has norm five and each forbidden-pair term has norm one, giving a
bond norm at most $32$. The matrix entries of $K_n$ are integers.

Read a word $w$ from left to right with an initially empty stack of
colors. An up letter pushes its color, a down letter must pop the
matching color from a nonempty stack, and a zero leaves the stack
unchanged. A valid word obeys these rules and ends with the empty
stack. Let $h_i(w)$ be its height after $i$ letters and set
$F(w)=\sum_{i=1}^{2n}h_i(w)$. The normalized ground vector is
\begin{equation*}
  \psi_n=Z_n^{-1/2}\sum_{w\ {\mathrm{valid}}}2^{F(w)}|w\rangle,
  \qquad Z_n=\sum_{w\ {\mathrm{valid}}}4^{F(w)}.
  \tag{C3}\label{eq:motzkin}
\end{equation*}
Indeed, the two local words in each move have the same effect on
the incoming stack and the same conditions for validity. Only the
height after the first letter of the pair changes. It is one
greater for the first local word, giving the amplitude ratio two
in~\eqref{eq:moves}. Forbidden patterns have zero amplitude.

Conversely, in the kernel each move propagates vanishing of an
amplitude in either direction and fixes the ratio of any nonzero
pair. Slide zeros past nonzero letters by the first two moves.
Consider an adjacent up--down pair in the nonzero subsequence.
A mismatch can be made adjacent in the word itself, forcing
amplitude zero. A match can be replaced by two zeros, shortening
the nonzero subsequence by two. When no such pair remains, the
subsequence consists of downs followed by ups. If it is nonempty,
one can move a down to the first site or an up to the last,
again forcing amplitude zero. Otherwise the word has reduced to
all zeros. Since each move preserves validity in both directions,
precisely the valid words reduce to this surviving component.
Their amplitudes are determined by that of the all-zero word,
and~\eqref{eq:motzkin} proves consistency. This gives frustration freeness
and uniqueness.

\subsection{Schmidt weights at the middle bond}\label{sec:stack}

Fix the entire middle stack $\sigma$ in order from bottom to top.
The allowed left prefixes and right completions form a Cartesian
product. Different stacks have disjoint prefix sets. Their sets of
completions are also disjoint, since reading a suffix backwards
from the final empty stack with pushes and pops interchanged
recovers $\sigma$. For fixed $\sigma$ the exponent $F$ splits into
a prefix sum and a suffix sum starting at height $|\sigma|$.
Thus each stack gives a rank-one coefficient block. Normalizing
the two vectors in each block gives a Schmidt decomposition
indexed by $\sigma$.

The squared Schmidt coefficients are the stack probabilities
under the law $4^{F(w)}/Z_n$ on valid words. Conditional on
$h_n=h$, all $2^h$ stacks have equal weight by recoloring the
matched pairs straddling the cut. Consequently
\begin{equation*}
  S_{\mathrm{chain}}=H(h_n)+(\log 2)\,\mathbb E h_n.
  \tag{C4}\label{eq:stack}
\end{equation*}
Every height is bounded by $m_i=\min(i,2n-i)$. A word of $n$ up
steps followed by the matching down steps attains
$\sum_i m_i=n^2$. On the event $h_n\le n/2$, unit height
increments give
\[
  m_i-h_i\ge n/2-2|i-n|\ge n/4
  \qquad\text{for } |i-n|\le n/8.
\]
There are at least $n/8$ such indices, so $F(w)\le n^2-n^2/32$
on that event. Use just one maximal word in the denominator and
at most $5^{2n}$ words in the numerator. By~\eqref{eq:stack},
\begin{equation*}
  \Pr(h_n\le n/2)\le 5^{2n}4^{-n^2/32}\longrightarrow 0,\qquad
  S_{\mathrm{chain}}\ge n(\log 2)/4\quad\text{eventually}.
  \tag{C5}\label{eq:concentration}
\end{equation*}
Indeed $\mathbb E h_n\ge (n/2)\Pr(h_n>n/2)$.

For an exact recurrence let $s_t(h)$ be the sum of squared prefix
weights at height $h$ after $t$ steps, including all colors and
requiring valid stack operations only up to time $t$. Start with
$s_0(0)=1$ and zeros elsewhere, and take missing entries to be
zero. For $h\ge0$,
\begin{equation*}
  \begin{aligned}
    s_{t+1}(h)&=4^h\big(s_t(h)+2s_t(h-1)+s_t(h+1)\big),\\
    Z_n\Pr(h_n=h)&=s_n(h)^2/8^h.
  \end{aligned}
  \tag{C6}\label{eq:recurrence}
\end{equation*}
There are two choices for a push and one legal pop from a positive
height. On the left each stack has weight $s_n(h)/2^h$. Reversing
a suffix and interchanging pushes and pops replaces the sum of
the heights after its steps by the sum before them. The latter is
larger by $h$. Thus the right weight per stack is the left weight
divided by $4^h$. Multiplication and summation over the $2^h$
stacks give the second identity.

\subsection{A common rescaling for all intervals}\label{sec:scale-chain}

For a nonempty interval $I$ let $K_n[I]$ keep exactly the
interactions supported inside $I$. No new end penalties are
imposed. The reduced state of~\eqref{eq:motzkin} shows that the kernel is
nonzero. The matrix is positive semidefinite with integer entries,
size at most $5^{2n}$ and norm at most $32(2n-1)+2\le64n$.
If the positive eigenvalues are $\lambda_1,\ldots,\lambda_t$,
their product is the absolute value of the lowest nonzero
coefficient of the characteristic polynomial, as is seen by
factoring out the power corresponding to the nullity. For $t>0$
the product is an integer at least one. Bounding all but the
smallest eigenvalue by $64n$ gives the estimate and the choice
of scale
\begin{equation*}
  \min_i\lambda_i\ge(64n)^{-(t-1)},\qquad
  c_n=(64n)^{5^{2n}-1}.
  \tag{C7}\label{eq:rescaling}
\end{equation*}
Thus every positive eigenvalue of $c_nK_n[I]$ is at least one,
with a vacuous bound for $t=0$. This integer choice works
simultaneously on all intervals without any spectral data.

\subsection{Stacks of chains and the exact gap}\label{sec:stacking}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:volume}]
At each transverse coordinate $y\in\{1,\ldots,2n\}^{D-1}$ put an
independent chain along the first coordinate. At every site add
a two-level spin and write $a_x=|1\rangle\langle1|$ on that spin.
The site dimension is $5\cdot2=10$. Set
\begin{equation*}
  H_n=c_n\sum_{y\in\{1,\ldots,2n\}^{D-1}}K_n^{(y)}
       +\sum_{x\in\Lambda_n}a_x
       +\sum_{\{x,x'\}:\ \|x-x'\|_1=1}a_x a_{x'}.
  \tag{C8}\label{eq:stack-hamiltonian}
\end{equation*}
The last sum runs over unordered nearest-neighbor edges inside
$\Lambda_n$, including the transverse edges. Combine terms on the
same support. All terms are positive and have range at most one.
Each longitudinal bond contains a move term of norm $5c_n$, so
positivity gives a grouped norm at least $5c_n$. The unique common
ground state is the tensor product of~\eqref{eq:motzkin} over the chains and
$|0\rangle$ over the additional spins.

A nonempty box intersects each chain it meets in one interval,
possibly a singleton. The restricted chains act on distinct factors.
Their eigenvalues add, and by~\eqref{eq:rescaling} every positive eigenvalue is
at least one. The additional spins act on separate factors. Each
energy is the number of flips plus the number of adjacent pairs
of flips inside the box, hence a nonnegative integer. A single flip has energy
exactly one. Tensoring it with any restricted chain ground vectors
attains this energy. This proves both bounds on the gap, even on
boxes containing no chain penalties.

There are $(2n)^{D-1}$ crossing edges and exactly that many
independent chains cut at the middle. The spectra of the marginals
multiply under tensor products, so the entropies add. Thus~\eqref{eq:concentration}
gives~\eqref{eq:volume}. The upper bound $|A_n|\log 10$ gives
$S(\rho_{A_n})=\Theta(n^D)$. In particular, for every fixed $p\ge0$,
\[
  \frac{S(\rho_{A_n})}
       {|\partial_{\Lambda_n} A_n|
          \log^p(2+|\partial_{\Lambda_n} A_n|)}
  \longrightarrow\infty. \qedhere
\]
\end{proof}

\subsection{A single interaction on the infinite lattice}

Partition the positive first-coordinate half-line into successive
intervals of lengths $2,4,6,\ldots$ and the nonpositive half-line
into their reflections under $x_1\mapsto1-x_1$. For every
transverse coordinate and every interval of length $2n$, use the
corresponding scaled chain with its own end terms. Keep the extra
spin terms of~\eqref{eq:stack-hamiltonian} everywhere. This defines a single interaction
of unbounded strength on $\mathbb Z^D$. Each finite box meets
finitely many chain segments, so the same proof gives gap exactly
one on every nonempty box.

The product state is the unique frustration-free state. Indeed,
its marginals on the complete chains and on each additional spin
are forced and pure. A pure marginal forces factorization since
the joint state is supported on its one-dimensional range tensored
with the remaining space. Every finite set is covered by finitely
many such factors. Taking half of an interval of length $2n$ and
a transverse box of side $2n$ gives the entropy bound of~\eqref{eq:volume}
with ambient boundary of order $n^{D-1}$. This formulation uses
only local restrictions and the common-kernel condition.

\subsection{Divergence of the interaction strength}\label{sec:divergence}

The choice in~\eqref{eq:rescaling} is crude, but any scalar that brings every
positive chain energy to at least one must diverge. Levine and
Movassagh~\cite{lm} proved an upper bound exponentially small in
the square of the length for the area-weighted colored chain in
their normalization. We give a variational argument for the
normalization in~\eqref{eq:moves}.

Set $f(w)=0$ if the middle stack is empty, and set $f(w)=+1$ or
$-1$ according to the bottom color otherwise. Multiply the
amplitudes of~\eqref{eq:motzkin} by $f$ to obtain $\xi$. Color exchange gives
$\langle\psi_n,\xi\rangle=0$, and
$\|\xi\|^2=\Pr(h_n>0)\to1$ by~\eqref{eq:concentration}. All moves off the middle bond
preserve the entire middle stack and therefore annihilate $\xi$.

On the middle bond the two stacks in a valid move differ by the
addition or deletion of a single top letter. When both are nonempty
the bottom color agrees, so those blocks still contribute zero.
For each move, fixing the exterior decomposes its action into
disjoint two-word blocks and a zero block. Only blocks of heights
zero and one can contribute. Each has norm five, and for a given
move the squared mass of $\xi$ in these blocks is at most
$\Pr(h_n\le1)$. The diagonal penalties vanish. Summing the six
move bounds and using the variational principle and~\eqref{eq:concentration} gives
\begin{equation*}
  \operatorname{gap}(K_n)
  \le\frac{\langle\xi,K_n\xi\rangle}{\|\xi\|^2}
  \le30\,\frac{\Pr(h_n\le1)}{\Pr(h_n>0)}
  \longrightarrow 0.
  \tag{C9}\label{eq:variational}
\end{equation*}
Thus even the full chain requires a divergent rescaling.

The longitudinal interactions in~\eqref{eq:stack-hamiltonian} have norm at least $5c_n$.
If unrestricted repetition on one support were allowed, a term $H$
of norm greater than one could be written as $\lceil\|H\|\rceil$
copies of $H/\lceil\|H\|\rceil$. The Hamiltonian, every restriction
and the ground state would be unchanged. This explains why
Theorem~\ref{thm:area} bounds the grouped interaction. A uniform
bound on the sum of incident norms at each site would also suffice.

More generally, $h_X\le Jp_X$ turns an absolute gap $\gamma$ into
a guaranteed gap $\gamma/J$ for the projector sum. A common change
of energy units leaves this ratio unchanged. In the present example
even the projector sums have no uniform gap. To see this, let
$K_{n,X}$ denote the unscaled local chain term on $X$, or zero,
and $a_X$ the corresponding one- or two-spin term. The range
projection $p_X$ of the grouped interaction obeys
\[
  p_X\le C_0(K_{n,X}+a_X)
\]
for some $C_0$ independent of $n$. In fact,
$\ker(c_nK_{n,X}+a_X)=\ker K_{n,X}\cap\ker a_X$ for all $c_n>0$,
and there are only finitely many types of the unscaled matrices.
Take $C_0$ to be the largest reciprocal of their smallest positive
eigenvalues. The trial vector of~\eqref{eq:variational} on one chain, tensored with
ground vectors on all other factors, is orthogonal to the common
ground vector. Its Rayleigh quotient for the projector sum is at
most $C_0$ times the quotient in~\eqref{eq:variational} and hence tends to zero.

\subsection{What the examples imply about gaps}\label{sec:gaps}

\paragraph{Removing gap control.}
Replace $c_n$ by one in~\eqref{eq:stack-hamiltonian} and divide the entire sum by $33$.
Each grouped term then has norm at most one, since a bond
contributes at most $32$ from the chain and one from the extra
spins. The unique ground state still satisfies~\eqref{eq:volume}, while the
gap tends to zero by~\eqref{eq:variational}. Thus normalization and frustration
freeness alone do not imply an area law. The two versions violate
different hypotheses of Theorem~\ref{thm:area}.

\paragraph{A global gap need not control the boxes.}
A separate example uses only projections on three consecutive
qubits. Set
\begin{equation*}
  p_1=|1\rangle\langle1|_1,\quad
  p_{12}=\frac{[\,|10\rangle+\varepsilon|01\rangle\,]}{1+\varepsilon^2},
  \quad p_{23}=I-|00\rangle\langle00|_{23},\quad \varepsilon>0.
  \tag{C10}\label{eq:three-qubits}
\end{equation*}
The first and third terms alone have kernel spanned by
$|000\rangle$ and gap one. All three terms are positive and kill
$|000\rangle$, while $|001\rangle$ has energy exactly one.
The full gap is therefore one. On the first two sites the
restriction of $p_1+p_{12}$ to the span of $|10\rangle,|01\rangle$
has trace two and determinant $\varepsilon^2/(1+\varepsilon^2)$.
Its eigenvalues are
\[
  1\pm(1+\varepsilon^2)^{-1/2}.
\]
The remaining basis vectors have energies zero and one. The
two-site gap tends to zero with $\varepsilon$. The line can be
embedded in a larger box by pinning all extra sites independently.

This separates the two gap hypotheses even for normalized,
frustration-free projector interactions with a unique ground state.
The ground state of~\eqref{eq:three-qubits} is a product. The example shows why
replacing the lower bounds in~\eqref{eq:detectability}, \eqref{eq:cube-violation} and~\eqref{eq:renewal} by a global
gap would require a new argument. It does not establish that a
box gap is necessary for the entropy conclusion in the presence
of a global gap. In one and two dimensions the global-gap results
of~\cite{hastings,aklv,oai} already give strict bounds in their
respective settings.

\section{Scope of the finite verification}\label{sec:checks}

Table~\ref{tab:scales} gives the color count, the exponents in~\eqref{eq:width}
and a sample evaluation of~\eqref{eq:scale}. The degree $k$ is large enough
that its binary length $\beta(k)$ is more informative than its
decimal expansion.

\begin{table}[htbp]
\centering
\caption{The powers of $b$ and the integer choice of scale.
The last two columns use $(q,r,j)=(10,1,7)$.}
\label{tab:scales}
\smallskip
\begin{tabular}{rrrrrr}
\hline
$D$ & $L$ & $\log_b w$ & $\log_b(M/B)$ & $\log_2 b$ & $\beta(k)$\\
\hline
1 &   3 & 2 &  2 &   64 &   53\\
2 &   9 & 3 &  6 &  128 &  102\\
3 &  27 & 4 & 12 &  256 &  200\\
4 &  81 & 5 & 20 &  512 &  387\\
5 & 243 & 6 & 30 & 1024 &  719\\
6 & 729 & 7 & 42 & 2048 & 1235\\
\hline
\end{tabular}
\end{table}

For $D=1,\ldots,6$ the companion program \texttt{verify.py} checks
the sufficient inequalities using integers for
$(q,r,j)=(2,1,1),(3,2,5),(10,1,7)$ and $B=1,3,31,10^6+3$.
All matrix calculations use integers or exact rationals. The program
checks~\eqref{eq:filter} by rational scalar recurrences and, for
degrees one through six, on a three-qubit matrix of known spectrum.
It does not construct the polynomials of the degrees in
Table~\ref{tab:scales}. A separate scalar check evaluates the
Chebyshev recurrence exactly at degrees 10, 20, 40 and 116.
It uses 65-digit \texttt{Decimal} arithmetic for the degree threshold
and error comparisons, including the square root, logarithm and
exponential.

In the same six dimensions the program enumerates the overlapping cube
offsets and compares the relative order of overlapping gates before
and after both scans on finite arrays. It checks a noncommuting
star extending along every axis, including the Schmidt rank on
every nontrivial bipartition of the active sites. A seven-site
chain with singleton transverse directions tests all $3^D$ color
slots on the one-excitation subspace. Here $b=2$ and coincident
clipped gates retain distinct labels. For a projection $Q$ the
identity
\[
  (I-zQ)^m=I+\big((1-z)^m-1\big)Q
\]
gives the signed multiplicities in the grouped product. The program
also multiplies one factor $I-zQ$ per label in written order, keeping
degrees zero through three. It compares each coefficient matrix with
its grouped counterpart and checks the full sweep separately at $z=1$.
On this sample every renewal after the first nonempty word is a
singleton. This lets the program use the ungrouped coefficients
and direct sweep powers to check each stabilized history coefficient
through degree three. At $z=1$ it compares the untruncated signed
history sum with direct powers of the sweep applied to
$P_{\mathrm{side}}$. These checks test the algebra independently
of~\eqref{eq:scale}.

Other checks include a noncommuting cube on eight spins, the two
inverse choices of~\eqref{eq:inverse} and the overlapping far gates of~\eqref{eq:transition}
on six spins, and direct enumeration of histories on three spins.
In the last example the elementary tests are the antisymmetric
projections on bonds $01$ and $12$, the sweep applies their
complements in that order and the cut is $01\mid 2$. At total
length cutoff two the signed sum has operator Schmidt rank four
and squared Frobenius distance $1/128$ from the projection onto
the symmetric subspace. Even the resulting upper bound
$4/\sqrt{128}$ on rank times operator norm error is below $1/2$.

For the Motzkin chain the checks include all words of lengths two,
four and six, selected height recurrences through length $128$ and
positive-spectrum certificates for every interval of chains of
lengths two and four. Four rational instances of~\eqref{eq:three-qubits} have
unit global gap and decreasing two-site gaps. The general dimension
bounds, convergence, infinite-volume passage and asymptotic entropy
estimates follow from the analytic proofs; Section~\ref{sec:checks}
serves as an independent finite numerical check alongside the Lean~4
formalization described below.

\section*{Formalization}

An accompanying Lean~4 formalization (\texttt{AreaLaw}) covers
Theorem~\ref{thm:area} (in finite volume with a unique frustration-free
ground state, in finite volume with arbitrary ground-space degeneracy,
and on the infinite lattice $\mathbb{Z}^D$), Lemmas~\ref{lem:local}--\ref{lem:count},
and the stacked weighted Motzkin construction of Proposition~\ref{prop:volume}.
Two scope boundaries should be noted. First, the stacked-chain
example of Proposition~\ref{prop:volume} (declared as
\texttt{AreaLaw.Motzkin.counterexample}) is formalized in explicit
coordinate quadratic-form terms via \texttt{hamiltonian},
\texttt{groupedExpectation}, and the half-cut matrix
\texttt{halfReduced}, sharing the spectral entropy functional
\texttt{opEntropy} rather than passing through the abstract
\texttt{Constraints} and \texttt{partialTrace} interface used in
Theorem~\ref{thm:area}. Second, Theorem~\ref{thm:area} assumes frustration freeness and a
uniform gap on rectangular boxes; a uniform global gap alone need not
give such a bound on subboxes, as equation~\eqref{eq:three-qubits} in
Section~\ref{sec:gaps} shows, while the finite numerical calibrations
of Section~\ref{sec:checks} remain handled by the standalone script
\texttt{verify.py}.

\section*{Author contributions and acknowledgments}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}